%% file: paper.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1.08in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\Sch}{\mathbf S}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\numberwithin{equation}{section}
\title{Asymptotic Foulkes' conjecture in every fixed dimension}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove Foulkes' conjecture in each fixed dimension $r$ for all
sufficiently large outer degrees $a$ and all inner degrees $b\ge a$.
In particular only
finitely many pairs can be exceptions in any fixed dimension.
We compare Schur coefficients uniformly down to $b=a+1$.
In the interior the logarithmic gain per step is determined up to a
bounded error by a product of row lengths. Near two rows the leading
terms can agree. We take the difference before Fourier inversion there,
and use a filtration by singleton parts when the first row dominates.
The fixed-dimension comparison and the quantitative gain bounds are
formalized in Lean~4.
\end{abstract}

\section{Introduction}
Write $m_{n,d}(\lambda)=[s_\lambda]h_n[h_d]$ for the multiplicity of
$\Sch_\lambda V$ in $\Sym^n(\Sym^d V)$ over $\C$, using Schur functions
and complete symmetric functions. Put
\[
            F=m_{a,b}(\lambda),\qquad Q=m_{b,a}(\lambda).
\]
Foulkes' conjecture \cite{Foulkes} asks whether $F\le Q$ for every
$\lambda\vdash ab$ when $a\le b$. We allow the shape and both degrees
to vary, fixing only the number of available rows.

\begin{theorem}\label{main}
For each positive integer $r$ there exists $a_0(r)$ such that
$F\le Q$ whenever $b\ge a\ge a_0(r)$ and $\ell(\lambda)\le r$.
Equivalently, for these degrees there is a $\GL_r(\C)$-equivariant embedding
\[
          \Sym^a(\Sym^b\C^r)\hookrightarrow\Sym^b(\Sym^a\C^r).
\]
\end{theorem}

The equivalence follows by complete reducibility. Brion
\cite[Corollary 1.3]{Brion} proved eventual comparison for fixed $a$.
In particular Theorem~\ref{main} leaves at most finitely many exceptional
pairs in each dimension. The uniform bounds of \cite{Quadratic,Sra,Peng}
cover all dimensions with a quadratic lower bound on $b$ in terms of
$a$. We use only $b\ge(a-1)^2$ from \cite[Theorem 1.3]{Sra}.
Our argument also covers consecutive degrees in fixed dimension.
It gives an existence threshold by subsequence selection.
The following quantitative result illustrates the effect of fixing
the dimension. A box of typical exponents of one inner monomial
has about $P_a$ points when $b$ is comparable to $a$. The ratio
$P_a/a$ compares this number with the number of factors in the
outer symmetric power.

\begin{theorem}\label{gain}
Fix $r\ge3$, $C>1$ and let $a<b\le Ca$, $a\to\infty$,
$\ell(\lambda)\le r$. Put
\[
                     P_a=\prod_{i=2}^r(1+\lambda_i/a).
\]
If $P_a/a\to\infty$, then $F,Q>0$ eventually and
\[
     \frac{\log Q-\log F}{b-a}=\log(P_a/a)+O_{r,C}(1).
\]
If $\lambda_2\ge\eps ab$ and $\lambda_3\ge\eps a$ for fixed
$\eps>0$, then eventually $Q/F\ge\exp(c(b-a))$ and $F>0$,
with $c=c(r,C,\eps)>0$.
\end{theorem}
For example, when $b=a+1$ and three rows each have a positive limiting
fraction of the boxes, with no further rows, $Q/F$ has order $a$.
Equal rows are allowed. In contrast Hermite reciprocity gives equality
on two rows. A central difficulty is to control cancellation in Weyl's
coefficient formula when several rows nearly agree.

Theorems~\ref{main} and~\ref{gain}, including the finiteness of exceptional
degree pairs in each fixed dimension, have been formalized in Lean~4.
The proof sources and verification instructions are available in the
\href{https://github.com/Galuisss/foulkes-fixed-dimension-lean}{public Lean repository}.

\subsection{Two sources of cancellation}
The character of $\Sym^n(\Sym^d\C^r)$ is
\[
 [t^n]\prod_{\alpha\in\mathbb N^r,\ |\alpha|=d}
                   (1-tx^\alpha)^{-1}.
\]
Here $\mathbb N$ includes zero. Passing to a Schur coefficient
alternates nearby weight counts. For a rectangular shape the first
Gaussian approximation to the alternating sum vanishes. We vary the
target exponents continuously after centering the Fourier integral.
An error estimate with derivatives then recovers the Vandermonde
factor of the shifted row lengths, including at consecutive shifted
weights.

There is a second cancellation between the two Schur coefficients
being compared. To see where it enters, single out the first two
letters. The factors using only those letters form a Gaussian binomial,
symmetric in its two dimensions. The other letters record how often
a factor leaves this binary subspace. For very small tails we can
compare the two binary products term by term before inversion. When
the typical number of parts approaches the outer degree, we instead
condition on the number using the other letters, interpolate between
the two logarithms, and estimate the derivative. This keeps a factor
of $b-a$ in a comparison whose error must still be small at $b=a+1$.

For shapes with a much longer first row we use a different consequence
of the same product. After the first letter is set to one, the remaining
exponents describe a vector partition. The two degree restrictions
bound respectively the number and the size of its parts. Removing
parts of size one gives enough freedom to choose a count close to its
mean while preserving the Schur coefficient lower bound. The exact
filtration behind this choice is Lemma~\ref{layers}.

\subsection{Plan of the proof}
We give the deduction first. All asymptotics below are along sequences.
We repeatedly pass to subsequences on which finitely many positive
ratios have limits in $[0,\infty]$. Constants in intermediate estimates
may depend on those limits. Symbols $\lesssim,\gtrsim,\asymp$ denote
one-sided and two-sided bounds by fixed positive constants.

Hermite reciprocity settles $r\le2$, so take $r\ge3$.
Suppose there are counterexamples with $a\to\infty$. Pad by zeros and
write $\lambda=(ab-|\mu|,\mu)$, $\mu=(m,\nu)$, $k=\lambda_3$.
The elementary stability and binary reductions of Section~\ref{exact}
give
\[
              m>a,\qquad k\ge2,\qquad 1\le b-a\le|\nu|\le(r-2)k .
\]
By Proposition~\ref{far}, which extends the first comparison of
Theorem~\ref{gain} to unbounded degree ratios, $P_a=O(a)$.
Thus $m=O(a^2)$. If $m\asymp a^2$ then $k=O(a)$ and $b=O(a)$.
For $k\asymp a$ apply Theorem~\ref{gain}, and for $k=o(a)$ apply
Proposition~\ref{binary} since $|\nu|=o(\sqrt m)$.

It remains to consider $m=o(a^2)$. Define positive real scales
\begin{equation}\label{scales}
 R=\prod_{i=2}^r\max(1,\lambda_i/R),\qquad A=m/R,\qquad H=a/A .
\end{equation}
The right side decreases weakly from infinity to one, so the solution
is unique. We have $R\ge\sqrt m$ and $R=O(a)$ since for $R\ge a$
the product is at most $P_a$. Thus $H\to\infty$.
\begin{itemize}
\item If $H/\log a\to\infty$, Proposition~\ref{shift} compares
increments by removing a horizontal strip and retaining a prescribed
number of nonsingleton parts.
\item If $H=O(\log a)$ and $k\gtrsim R$, Proposition~\ref{mixed}
compares the two truncated products. This is the range where the
constraint on the number of parts can change from active to inactive.
\item If $H=O(\log a)$ and $k=o(R)$, then $R=\sqrt m$,
$m\gtrsim a^2/(\log a)^2$ and $|\nu|=o(\sqrt m)$.
Proposition~\ref{binary} again applies.
\end{itemize}
These alternatives exhaust subsequences and prove Theorem~\ref{main}
once the indicated results are established.

\input{exact}
\input{integrals}
\input{gain}
\input{parts}
\input{shift}
\input{transition}
\input{binary}

\input{references}
\end{document}

%% file: exact.tex
\section{Exact reductions}\label{exact}
Write $M_{n,d}(\mu)=m_{n,d}(nd-|\mu|,\mu)$ when the displayed list
is a partition, and zero otherwise. In an alphabet $X$ of length $t$
let $\mathcal H=\sum_{j\ge0}h_j$, $W=\mathcal H^{-1}=\prod_i(1-x_i)$.
Weyl extraction at the first letter, set equal to one by homogeneity,
gives the first-row formula (see also \cite[Section 6]{Sarkar})
\begin{equation}\label{row}
 M_{n,d}(\mu)=[s_\mu]W h_n[1+h_1+\cdots+h_d]
 \qquad(nd-|\mu|\ge\mu_1).
\end{equation}
The factor $W$ consists of the Weyl factors crossing the first letter.
Multiplication of highest vectors by the first pure power shows that
$M_{n,d}$ is nondecreasing in $n$. For $d\ge\mu_1$ its value is
independent of $d$ when the displayed partition is legal. Indeed any
new factor of degree $>\mu_1$ contributes a horizontal strip too wide
for $\mu$, by embedding symmetric powers in tensor powers.
Consequently $m=\mu_1\le a$ gives comparison from the diagonal for
fixed $r$ and $a\ge r$.

\subsection{A binary reduction}
Let $U$ be two-dimensional and $P_j=\Sym^j U$.
The transpose of canonical multiplication on dual spaces tests
homogeneous equations of degree $a$ on degree-$b$ forms by restricting
to products of $b$ linear forms. Its kernel is the space of equations
vanishing on these products. This follows by polarization of the
evaluation pairing. We work in the coefficient ring of the forms,
so that the letters below are formal variables.

\begin{lemma}\label{normal}
Comparison holds when $b\ge a+|\nu|$, and also when $\nu$ is a single
column and $b\ge a$.
\end{lemma}
\begin{proof}
Mark occurrences of letters outside $U$ by distinct letters $z_j$,
using polarization. A kernel copy of shape $\lambda$ gives a nonzero
equation of total marked degree $|\nu|$ by taking the first two
rows on $U$ and the remaining rows on the extra letters (the
highest-weight branching summand). For a single column we may alternate
all markers. No coefficient containing two markers then contributes.
For a squarefree binary form $A=\prod x_i$, $x_i\in U$, the $A/x_i$
form a basis of $P_{b-1}$ by evaluation at the roots. Hence the first
marked coefficients of $\prod_i(x_i+\sum c_{ij}z_j)$ can be assigned
arbitrarily. Density proves the claim, including the unmarked case.

For the other assertion we exclude all equations multilinear in $q$
markers if $b\ge a+q$, by induction on $q$. We have just treated
$q=0,1$. For $q=2$ the part involving both markers in one coefficient
has the form $f(A;D)$ of degree $a-1$ in $A\in P_b$ and linear in
$D\in P_{b-2}$. Evaluation on $(x^2-(z_1+z_2)^2)H$ gives
$f(x^2 H;H)=0$ for all $H\in P_{b-2}$. We verify that this forces $f=0$.

Fix an alternating bracket on $U$. With $A=\prod x_i$ put
$D_{ij}=[x_i,x_j] f(A;A/(x_i x_j))$ for $i\ne j$, $D_{ii}=0$.
The three-term bracket identity gives $D_{ij}+D_{jk}+D_{ki}=0$,
so $D_{ij}=g_i-g_j$ for $g_i=b^{-1}\sum_j D_{ij}$.
With $E=P_a^*$ and $n=a+1$, $g_1$ belongs to
$\ker(E\otimes\Sym^{b-1}E\to\Sym^b E)=\Sch_{(b-1,1)}E$.
Alternating the first two slots, dividing by the bracket and setting
them equal kills $g_1$ by the identity for $f$. This operation is
the binary Wronskian on $\bigwedge^2 E$.

For clarity we give the Koszul argument of \cite{AFPRW} in this case.
On the Grassmannian of two-planes in $E$ let $T$ be the dual tautological
bundle, $\mathcal O(1)=\det T$. The image $K$ of the dual Wronskian
in $\bigwedge^2 E^*$ has dimension at most $2n-3$ and is base-point
free, since two independent binary forms have nonzero Wronskian.
The map in question is dual, up to scalar, to
\[
 K\otimes H^0(\Sym^{b-2}T)\longrightarrow H^0(\Sym^{b-2}T(1)).
\]
Indeed for the full exterior square this is the unique Pieri projection,
dual to alternation on two slots. Twist the exact Koszul complex of
$K$ by the target bundle. Surjectivity follows if
$H^{i-1}(\Sym^{b-2}T(1-i))=0$ for $2\le i\le2n-3$.
The shifted weights in Borel--Weil--Bott are
$(b+n-2-i,n-1-i,n-3,\ldots,0)$. They repeat unless $n\le i\le b$,
when the only possible degree is $n-2<i-1$. For $n=2$ the range
is empty. Thus $g_1=0$. For fixed $i$ the $A/(x_i x_j)$, $j\ne i$,
span $P_{b-2}$ for distinct roots, giving $f=0$. The first-coefficient
argument finishes $q=2$.

Suppose $q\ge3$ and let $F_0$ be such an equation. Shearing any
$x\in U$ to $x+\alpha(x)z_h$ leaves $F_0$ unchanged, since the
difference involves equations of smaller marked degree. For
$L=x+\sum c_jz_j$ and arbitrary degree-$(b-1)$ form $B$,
\[
                    \partial_{c_h}F_0(LB)=0 .
\]
Indeed each coefficient using $c_h$ vanishes for split $B$ and the
induction applies at $(a,b-1)$. At $P=\prod_{i=1}^b L_i$ put
$G_J(S)=d(F_0)_P(z_J S)$, $z_J=\prod_{j\in J}z_j$, $S\in P_{b-|J|}$.
Choose $J$ maximal in size with $G_J\ne0$ and write $s=|J|$.
If $h\notin J$, differentiate the preceding identity at $L=L_i$
in the $B$ direction $z_J S$, $S\in P_{b-s-1}$. Larger sets vanish,
so $\partial_{c_{ih}}G_J(x_i S)=0$. This functional on $P_{b-s}$
must be a multiple of evaluation at the zero of $x_i$. Its polynomial
degree in $x_i$ is at most $a-2$, whereas the evaluation coordinates
are coprime of degree $b-s>a-2$. Thus it vanishes for every $i$,
contradicting degree one in marker $h$.

Hence $s=q$. Put $I=J\setminus\{h\}$. The same differentiation gives
$\partial_{c_{ih}}G_I(x_i S)=-G_J(S)$ for $S\in P_{b-q}$.
Shear invariance applied to both point and direction gives
\[
 \sum_i\alpha(x_i)\partial_{c_{ih}}G_I(T)+G_J(\partial_\alpha T)=0 .
\]
Set $T=y_j S$ and sum over a basis $y_j$ and its dual $\alpha_j$.
Euler's identity yields $(2-q)G_J(S)=0$, a contradiction. Thus the
whole gradient vanishes on split forms. Every derivative in a
coefficient involving a marker now vanishes identically by induction
at $(a-1,b)$ (degree zero is immediate), so $F_0=0$.
\end{proof}

\subsection{Comparing increments}
In the range $m=o(a^2)$ and fixed $t=r-1$, first rows are legal
throughout the following comparisons. Put
\[
 K_n=M_{n,a}(\mu)-M_{n-1,a}(\mu),\qquad
 T_n=M_{a,n}(\mu)-M_{a,n-1}(\mu),\qquad n>a.
\]
Thus $Q-F=\sum_{a<n\le b}(K_n-T_n)$. Define
\[
 E(X)=\prod_{|\beta|\ge2}(1-X^\beta)^{-1},\qquad X=(x,Y).
\]
We will use
\begin{align}
 T_n&\le\sum_{\mu/\sigma\ {\rm horizontal},\ |\mu|-|\sigma|=n}
                [s_\sigma]E,\label{upper1}\\
 T_n&\le[x^{m-n}s_\nu(Y)]E .\label{upper2}
\end{align}
In the second bound we may replace $E$ by
$[z^{a-1}]\prod_{\beta\ge0}(1-zX^\beta)^{-1}$.
To see this, dehomogenize the first coordinate of each of the $a$
rows to one. Highest vectors for the first letter are precisely
simultaneous translation invariants of row degree at most $n$,
symmetric in the rows. Indeed the raising operators become simultaneous
derivatives and homogenization recovers the original vector.
Taking top degree $n$ in the last row has kernel the previous space,
by symmetry. Its image lies in $\Sym^n\C^t$ times the translation
invariants on $a-1$ rows, since translation leaves the leading
coefficient invariant. The latter ring is generated by polarized
power sums of degrees at least two on centered rows, by expanding
products of power sums and inducting on collisions of row labels.
Hence its character is bounded coefficientwise in the Schur basis
by $E$, or by the character of all symmetric row polynomials.
Apply Pieri, then branch at $x$. Each $\sigma$ in \eqref{upper1}
interlaces $\nu$ and $|\sigma|-|\nu|=m-n$, giving \eqref{upper2}.
In particular $T_n=0$ for $n>m$.

\begin{lemma}\label{layers}
Let $B_j(\rho)=[s_\rho]W h_j[h_2+\cdots+h_a]$.
If $(p-1-t)a\ge|\mu|+m$ and $p\le n$, then
\[
 K_n\ge\sum_{j=p}^n
     \sum_{\mu/\rho\ {\rm horizontal},\ |\mu|-|\rho|=n-j}B_j(\rho),
 \qquad B_j(\rho)\ge0
\]
for the indicated terms.
\end{lemma}
\begin{proof}
Let $V=\C x_0\oplus U'$, $\dim U'=t$, $A=\Sym(\Sym^a V)$,
$C_d=\bigoplus_{i<d}x_0^{a-i}\Sym^i U'$, $A_d=A/(C_d)$.
The abelian algebra of translations acts by $E_{0i}$.
On $A[j]$ its positive cohomology at $\sigma$ vanishes if
$ja-|\sigma|\ge\sigma_1$. Indeed the differential is
$\sum E_{0i}\otimes\epsilon_i$ with exterior multiplication $\epsilon_i$.
With invariant unitary metrics its Laplacian in degree $q$ is
\[
 \sum_i E_{i0}E_{0i}+qE_{00}-\sum_{i,l}E_{li}\otimes\epsilon_i\iota_l.
\]
On $\Sch_\sigma\subset\Sch_\gamma\otimes\bigwedge^q U'$ the middle
term is $q(ja-|\sigma|+q)$. If $\sigma/\gamma$ adds boxes in
rows $i_1<\cdots<i_q$, the last sum before subtraction is
$\sum_h(\gamma_{i_h}+h-i_h)\le q(\sigma_1-1)$, by subtracting the
two individual quadratic Casimirs from the tensor product Casimir
and dividing by two. Its eigenvalue on $\eta$ is
$\sum\eta_i(\eta_i+t+1-2i)$. This proves positivity.

The same vanishing holds on $A_d[j]$ at all $\rho\subseteq\mu$
if $(j-\dim C_d)a\ge|\mu|+m$. Resolve by the Koszul complex of
the variables $C_d$, filtering exterior powers by $U'$-degree so
translations act trivially on successive quotients. Only subshapes
of $\mu$ enter. Taking cohomology termwise leaves a complex in
nonpositive degrees. Its Euler characteristic on the quotient equals
the character of invariants, obtained by multiplying by $W$.
For $d=2$ this gives $B_j$, and for $d=1$ in degree $n$ it gives
$K_n$ by \eqref{row}.

In $A_1$ let $J$ be generated by the degree-one letters
$x_0^{a-1}U'$. The degree-$n$ part of $J^{n-p+1}$ has vanishing
first cohomology at $\mu$. Indeed the resolution of $J^q$ for
$q=n-p+1$ has terms $\Sch_{(q,1^i)}U'\otimes A_1[p-1-i]$,
$0\le i<t$. This follows by truncating the polynomial Koszul
complex to coefficient degrees at least $q$, whose only new homology
is at the truncation and is the indicated hook by Pieri.
The linear syzygies are translation invariant on their generating
spaces, so the resolution is equivariant. The vanishing just proved
applies since $p-1-i\ge p-t$. Invariants therefore surject onto those
of the quotient. Filtering that quotient by $J$ gives pieces
$\Sym^{n-j}U'\otimes A_2[j]$, $p\le j\le n$, with vanishing higher
cohomology. Their invariant multiplicities add, giving the lemma.
\end{proof}

%% file: integrals.tex
\section{Schur extraction with several row scales}\label{saddle}
We first treat comparable degrees. The same Fourier argument will
also be used for vector partitions. We spell out the treatment of
equal rows, since an absolute error estimate in a local limit theorem
would lose the sign at a wall of the Weyl chamber.

Take $L\to\infty$, $N=n/L$ and $D=d/L$ in a compact subinterval of
$(0,\infty)$. Pass to a subsequence where all ratios of positive
rows to each other and to $1,L,L^2$ have limits. Let the first $l$
rows grow and the rest be a fixed partition $\tau$. The first $k$
rows have order $L^2$. Group them together, and among the remaining
growing rows group lengths with finite positive limiting ratio.
Choose one representative $j$ per group. Use the following scales
and logarithmic coordinates, with $\sum_{i\le k}z_i=0$.
\[
\begin{array}{c|ccc}
 &M_i&e_i&\log x_i\\ \hline
 i\le k &L&1&z_i/L\\
 \lambda_i/L\to\infty,\ i>k &\lambda_j/L&1&w_i/M_i\\
 \lambda_i\asymp L &1&1&w_i\\
 \lambda_i=o(L)&1&\lambda_j/L&\log e_i+w_i
\end{array}
\]
Call the last group of scales sparse. Let $\Pi$ project orthogonally
onto $E_k=\one^\perp\subset\mathbb R^k$, and put
\[
 H_* = L^{k-1}\prod_{i>k}^l M_i,\quad t=(L/H_*)e^u,\quad
 G_d(t,x)=\prod_{|\alpha|=d}(1-tx^\alpha)^{-1},\quad
 f_L=L^{-1}\log G_d .
\]
Here products use the $l$ growing coordinates only. Put $v=(u,z,w)$
in $\mathbb R\oplus E_k\oplus\mathbb R^{l-k}$, and let $E_0$ multiply
the $w_i$ directions by $e_i$, acting identically elsewhere. Define
\[
 \Lambda_i=\lambda_i+(l+1)/2-i,\qquad
 p=(N,L^{-2}\Pi\Lambda_{1:k},(\Lambda_i/(LM_i e_i))_{i>k}).
\]
Use $p_i$ for the row coordinates of $p$. Write
$\Delta_{\mathcal G}(p)=\prod_{i<j\ {\rm in\ same\ group}}(p_i-p_j)$
and $U_{ij}=\sqrt{e_i/e_j}/M_j$.

\begin{lemma}\label{int}
Suppose either $H_*/L\to\infty$, or $k=2$ and $\lambda_3=O(L)$.
The saddle equation $E_0^{-1}\nabla f_L=p$ has a unique real solution
in the domain of convergence for large $L$. At that point put
$S_L=\log G_d-n\log t-\sum_{i\le l}\Lambda_i\log x_i$. Then
\begin{equation}\label{intformula}
 m_{n,d}(\lambda)=
 \frac{\sqrt k}{(2\pi)^{l/2}}\,
 \frac{L^{|\tau|-l/2}\prod_{i<j\le l}U_{ij}}
 {L^{k-1}\prod_{i>k}^l M_i\sqrt{e_i}}\,
 e^{S_L}\Delta_{\mathcal G}(p)(C_L+o(1)).
\end{equation}
Along subsequences with convergent normalized data, $C_L$ has a
positive finite limit. For a common shape and scales, if $n/d\to1$,
the two $C_L$ obtained by interchanging $n,d$ have ratio tending to one.
\end{lemma}

\subsection{The real equations}
For fixed scales vary $p$ continuously on compact convex sets invariant
under permutations inside each group, with nonleading coordinates
positive and $p_i+ND/k>0$ in the leading group. Such sets can be
chosen with all these inequalities uniform along our subsequence.
Temporarily use independent small complex variables $q_i=x_i$ for
sparse letters. In all other nonleading directions take $w_i<0$.
The expansions below hold on small complex neighborhoods of compact
subsets of the stated domains, hence with all fixed orders of derivatives.

If $H_*/L\to\infty$, let $\Omega_D=\{y\ge0:\sum_{i\le k}y_i=D\}$
with measure in its first $k-1$ coordinates (point evaluation if $k=1$).
Then
\begin{equation}\label{pressure1}
 f_L=\mathcal F+o(1),\qquad
 \mathcal F=e^u\int_{\Omega_D}e^{z\cdot y}\dd y
       \prod_{i>k,\ M_i\to\infty}(-w_i)^{-1}
       \prod_{i>k,\ M_i=1}(1-x_i)^{-1}.
\end{equation}
Indeed expand $L^{-1}\sum_{h\ge1}t^hh_d(x^h)/h$.
At $h=1$ and nonleading total $j$, the normalized leading simplex
sum differs from the integral by $O((1+j)/L)$, by subdivision into
mesh cubes, also valid for $j>d$ with zero sum. Each normalized
geometric sum has absolute first moment $O(M_i)=o(L)$.
For $h\ge2$ use $|h_d(x^h)|\le B^h H_*$ for a fixed $B$.
With sparse letters set to zero the limiting equations first give
$\mathcal F=N$. The gradient of the log simplex integral must then
give the prescribed interior mean. Its Hessian on $E_k$ is positive
definite by the covariance formula, and its logarithm minus the
linear term is coercive. Indeed in every unit direction the maximum
over the simplex exceeds the value at the mean by a uniform positive
amount, still true on a cap of uniformly positive volume.
For other coordinates solve $-1/w_i=p_i/N$ or
$e^{w_i}/(1-e^{w_i})=p_i/N$, then determine $u$. The Hessian is
positive definite by the same covariance argument and the exponential in $u$.

In the second case write $(z_1,z_2)=(z,-z)$, require $u+D|z|<0$, and set
$F_\alpha(y)=-\log(1-e^{u+Dz-2zy}x_{3:l}^\alpha)$.
Euler summation gives
\begin{align}
 f_L&=\mathcal F+L^{-1}\mathcal F_1+O(L^{-2}),\qquad
 \mathcal F=\sum_{\alpha\ge0}\int_0^D F_\alpha(y)\dd y,\label{pressure2}\\
 \mathcal F_1&=\sum_\alpha\left(\frac{F_\alpha(0)+F_\alpha(D)}2
 -|\alpha|F_\alpha(D)-z|\alpha|\int_0^D\partial_u F_\alpha(y)\dd y\right).
 \nonumber
\end{align}
For each $\alpha$ the exact mesh is $0\le j\le d-|\alpha|$, $y=j/L$,
with $u$ replaced by $u-z|\alpha|/L$. Apply the trapezoid rule and
Taylor expansion for $|\alpha|\le L^{1/3}$. The errors are bounded by
$O(L^{-2})$ times a polynomial in $|\alpha|$ times geometric decay,
and the rest is negligible to every power.
Set sparse letters to zero. In variables $A_0=-u-Dz$, $B_0=-u+Dz$,
minimize
\[
 \mathcal F+(N-\sigma/D)A_0+(\sigma/D)B_0-\sum_{i>2}p_i w_i,
 \qquad \sigma=ND/2-(p_1-p_2)/2
\]
with the sum over nonsparse letters. Since $0<\sigma<ND$, sublevel
sets are bounded. The sum diverges if any $w_i$ tends to zero or if
both endpoints tend to zero. At a single zero endpoint its inward
derivative is $-\infty$ already for $\alpha=0$. Thus the minimum is
interior. The functions $1,y,\alpha_i$ are linearly independent on
the support, giving a positive definite Hessian.

In both cases put $q_i=e_i e^{w_i}$ back. After division by $e_i$
the limiting sparse equations are
$e^{w_i}\partial_{q_i}\mathcal F|_{q=0}=p_i$ with strictly positive
derivative coefficient. The limiting Jacobian is block triangular
and invertible. The implicit function theorem gives smooth convergence
of the solution with all fixed derivatives in $p$. Strict convexity
gives uniqueness since the exponent vectors $(1,\alpha)$ span modulo
the degree relation. The normalized Hessian
$A_L=E_0^{-1/2}\nabla^2 f_L E_0^{-1/2}$ tends to the nonsparse
Hessian plus a diagonal sparse block with entries $p_i$. Mixed
derivatives involving distinct sparse indices have all corresponding
$q_i$ as factors. Thus the normalized derivatives of the Hessian
remain bounded also with arbitrary sparse phases.

\subsection{Alternation and bounded rows}\label{alternation}
Extract $[t^nx^\lambda]$ after multiplying by
$\prod_{i<j}(1-x_j/x_i)$. For the bounded tail substitute $y/L$,
factor out $L^{|\tau|}$ and extract
\[
 B_\tau=[y^\tau]\prod_{i<j}(1-y_j/y_i)
          \prod_{i\le l,j}(1-y_j/(Lx_i))
          \frac{G_d(t,x,y/L)}{G_d(t,x)} .
\]
Since $Lx_i\to\infty$, the cross factors tend to one.
The logarithm of the ratio expands as
\[
      \sum_{h\ge1}\sum_{j=1}^d
        \frac{t^h h_j(y^h) h_{d-j}(x^h)}{hL^{hj}} .
\]
Only $h=j=1$ survives. In the first regime use the geometric bound
above. In the second use $|t|^h h_{d-j}(|x|^h)\le C L c^h$ with $c<1$.
Thus $B_\tau$ is bounded on all phases and at the real saddle converges
smoothly to
\[
 [s_\tau]\exp(\gamma\textstyle\sum y_i)=
          \gamma^{|\tau|} f^\tau/|\tau|!>0,\qquad
 \gamma=\lim t h_{d-1}(x)/L ,
\]
where $f^\tau$ counts standard tableaux. Positivity of $\gamma$ follows
by the same Riemann sums with only the first logarithmic term.

Combining the remaining Weyl factors with the monomial extraction
changes $\lambda$ to $\Lambda$ and leaves $\prod U_{ij}$ times
\[
             W_0=\prod_{i<j\le l}
       \frac{2\sinh((\log x_i-\log x_j)/2)}{U_{ij}} .
\]
For different groups each quotient tends to a positive number at the
real saddle, by the scale definitions. Within a group its limit is a
difference of $z$'s or $w$'s, or twice the hyperbolic sine of a half
difference. Dividing by $p_i-p_j$ gives a positive smooth limit even
at equality. Indeed swap two coordinates and integrate the Hessian
along the segment joining the two solutions. Equivariance and positive
definiteness bound the ratio of the differences above and below.
For sparse coordinates use the explicit limiting logarithm of $p_i$.
These conclusions hold with all fixed derivatives after division by
the differences, by the integral remainder formula.

We record how we will use this observation. On a symmetric convex
parameter box, let a smooth alternating error tend to zero in $C^J$,
where $J$ is the number of within-group pairs. Divide successively
by each $p_i-p_j$ using the integral of a first derivative starting
at the midpoint of the two coordinates. Each quotient still vanishes
on the other equality hyperplanes by continuity. The error is therefore
$o(1)\Delta_{\mathcal G}(p)$, even at gaps of one lattice unit.
Only the normalized integral needs this continuous extension.

\subsection{Localization}
Use phases $\psi,\phi$ for $t,x$. Fix $\phi_k=0$ initially. Subtract
the leading mean phase from every letter and add $d$ times that mean
to $\psi$. By homogeneity and periodicity the leading phases now
range over the projection of $[-\pi,\pi]^{k-1}\times\{0\}$ to $E_k$,
the others over full circles, and the measure factor is
$\sqrt k/(2\pi)^l$. We have
\begin{equation}\label{box}
 \left|\frac{G_d(te^{\ii\psi},xe^{\ii\phi})}{G_d(t,x)}\right|
 \le\exp\left(-c L\left[
 \psi^2+\min(1,L^2|\phi_{1:k}|^2)+
 \sum_{i>k}e_i\min(1,M_i^2\phi_i^2)\right]\right).
\end{equation}
Indeed retain the first logarithmic term in the loss of real part.
Choose $\alpha_i$, $i\ne k$, independently from
$0,\ldots,\lfloor c_0 M_i\rfloor$ for growing $M_i$, and $0,1$
otherwise. Complete to degree $d$ with $\alpha_k$. For small fixed
$c_0$ these are legal and $tx^\alpha/L$ dominates a constant times
the product of uniform interval laws and two-point laws of odds $e_i$.
The modulus loss for an interval $0,\ldots,m$ is at least
$c\min(1,m^2\theta^2)$ at principal phase $\theta$, by taking the
difference of independent copies for $m|\theta|\le4$ and the geometric
sum otherwise. The two-point loss is at least $ce_i\theta^2$.
Thus all phase differences with $\phi_k$ are controlled. The leading
differences are principal and control $\phi_k$, so $M_i\le L$ allows
the other differences to be replaced by $\phi_i$. Unless some
nonsparse term already gives constant loss, the second moment of
$\alpha\cdot\phi$ on this box is bounded by the sum of these terms.
The triangle inequality for $1-e^{\ii\psi}$ finishes \eqref{box}.

Restrict nonsparse scaled phases $h=(\psi,L\phi_{1:k},(M_i\phi_i)_{i>k})$
to a small fixed ball in those coordinates, retaining all sparse phases.
The discarded part is exponentially small, even after polynomial
losses. Set $y=\sqrt L E_0^{1/2}h$. The centered exponent is
\[
 L\big(f_L(v+\ii h)-f_L(v)-\ii\langle\nabla f_L(v),h\rangle\big).
\]
Its fixed $p$ derivatives are $O(|y|^2)$ by the Hessian bounds.
On bounded $y$ it equals $-y^t A_L y/2+o_{C^J}(1)$ since
$L e_i\to\infty$. The normalized Weyl factors and their derivatives
are bounded by fixed polynomials in $y$. Equation~\eqref{box} gives
an integrable Gaussian majorant times a polynomial. Consequently the
local integral after scaling is
\[
 (2\pi)^{l/2} B_\tau W_0/\sqrt{\det A_L}+o_{C^J}(1).
\]
Both terms are alternating under group permutations on the fixed
integration domain. Divide the error as in Section~\ref{alternation}.
The lattice differences are at least inverse powers of $L$, so the
discarded part is negligible. The Jacobian gives \eqref{intformula}
with $C_L=B_\tau W_0/(\Delta_{\mathcal G}(p)\sqrt{\det A_L})$.
All limits just computed agree after interchanging asymptotically
equal degrees. This proves Lemma~\ref{int}.

%% file: gain.tex
\section{Gain for comparable degrees and reduction of large ratios}
\begin{proof}[Proof of Theorem~\ref{gain}]
Use $L=a$ and $\beta=b/a$. The two multiplicities have the same
scales, shifts and within-group differences. Here $H_*\asymp P_a$.
When $P_a/a\to\infty$, at either saddle $t\asymp a/P_a$,
$1\le\max x_i\le e^{B/a}$, and both products converge. For positive
$y$ in $l$ letters,
\[
 (\max y_i)h_j(y)\le h_{j+1}(y)\le
              (\max y_i)\frac{j+l}{j+1}h_j(y)
\]
by marking one occurrence in a monomial. Thus
\[
 0\le\log G_b-\log G_a
 \le\sum_{h\ge1}\frac{t^h h_a(x^h)}h(e^{B'h(b-a)/a}-1)=O(b-a).
\]
For the last estimate use $h_a(x^h)\le B_0^hH_*$, $tH_*=O(a)$.
At either point the target exponent minus the source exponent is
$-(b-a)\log t+\log G_a-\log G_b$. Evaluating at the two minima
bounds their difference from both sides. Lemma~\ref{int} gives the
first assertion. Uniformity follows since any sequence with unbounded
error admits the scale subsequence just considered.

For the second assertion the remaining case has $\lambda_3/a$
tending to a finite positive limit. Use \eqref{pressure2}.
Set $\theta=2z$, $u'=u+Dz$, $\omega_i=\log x_i$ for $i>2$,
$c_i=\Lambda_i/L$ and $\sigma=ND/2-(\Lambda_1-\Lambda_2)/(2L^2)$.
Both $c$ and $\sigma$ are unchanged on interchanging $N,D$. Put
\begin{align*}
 g_D(q,\theta)&=\int_0^D-\log(1-e^{q-\theta y})\dd y,\\
 \Phi_{N,D}&=\min\left\{\sum_{\alpha\ge0}g_D(u'+\omega\cdot\alpha,\theta)
                  -Nu'+\theta\sigma-\omega\cdot c\right\}.
\end{align*}
The minimum is over $u'<\min(0,D\theta)$, $\omega_i<0$.
The saddle exponent is $L\Phi_{N,D}+\mathcal F_1(v_0)+O(L^{-1})$
at the continuous minimizer $v_0$. Indeed the normalized gradient
equations differ by $O(L^{-1})$ even for sparse coordinates because
their derivatives contain $e_i$. The two solutions differ by
$O(L^{-1})$, and the first variation at the minimum vanishes.
The bounded correction terms on the two sides differ by $o(1)$
when $\beta\to1$.

Let $f_\theta(y)=(1-e^{-\theta y})/\theta$, $f_0(y)=y$. Direct
minimization gives
\[
 J_D(h,\theta)=\min_q(g_D(q,\theta)-hq)
 =\int_0^h\log\frac{f_\theta(D+y)}{f_\theta(y)}\dd y
 =J_h(D,\theta).
\]
Indeed $e^q=f_\theta(h)/f_\theta(D+h)$, so differentiate in $h$
and use the value at zero. At the source minimum let $h_\alpha$
be the derivative in $q$ for the summand of color $\alpha$.
Then $\sum h_\alpha=1$, $\sum\alpha h_\alpha=c$.
Both $s=\sum_{\alpha\ne0}h_\alpha$ and $1-s$ are bounded below,
using the unit color for the third letter and the zero color.

At the target minimizing $\theta_*$,
$\Phi_{1,\beta}\le\sum_\alpha J_\beta(h_\alpha,\theta_*)+\theta_*\sigma$.
Indeed this convex function of $\theta_*$ has zero derivative and
equality at the source parameter, by partial minimization and exponential
decay in the colors. For the target increase only $h_0$ to $\beta-s$,
preserving both constraints with the new total. Minimizing each
summand independently gives
$\Phi_{\beta,1}\ge J_1(\beta-s,\theta_*)+
 \sum_{\alpha\ne0}J_1(h_\alpha,\theta_*)+\theta_*\sigma$.
With $U(y)=\log(f_{\theta_*}(\beta+y)/f_{\theta_*}(1+y))$,
symmetry of $J$ now yields
\[
 \Phi_{\beta,1}-\Phi_{1,\beta}
 \ge\int_0^s U(-y)\dd y-\sum_{\alpha\ne0}\int_0^{h_\alpha}U(y)\dd y
 \ge\int_0^s(U(-y)-U(0))\dd y\ge c_0(\beta-1)s^2 .
\]
The last step uses $-(\log f_\theta)''(x)=\theta^2/(4\sinh^2(\theta x/2))$
with limit $1/x^2$, bounded below on the required range.
Thus $\log(Q/F)\ge c_1(b-a)-O(1)$, and the error becomes $o(1)$
for bounded $b-a$ by Lemma~\ref{int}. Subsequence selection gives
the asserted uniform positive constant.
\end{proof}

\begin{proposition}\label{far}
If $P_a/a\to\infty$ then $Q\ge F$ eventually for arbitrary $b>a$.
\end{proposition}
\begin{proof}
Write $W'=P_a/a$. Dropping the degree cap on the last $r-1$ letters
bounds $F$ by the corresponding weight multiplicity. At $t=1/W'$,
$x_i=\exp(-1/(1+\lambda_i/a))$ for $i\ge2$, this gives
\[
 F\le t^{-a}\prod_{i\ge2}x_i^{-\lambda_i}
         \prod_{\alpha\in\N^{r-1}}(1-tx^\alpha)^{-1}
 \le \exp(a\log W'+O_r(a)).
\]
Conversely, for $n\asymp a$ and
$\eta\vdash an$ with $W''=P_a(\eta)/a\to\infty$,
\[
                \log m_{n,a}(\eta)\ge n\log W''-O(a)
\]
by Lemma~\ref{int}, since $t\asymp1/W''$, $\max\log x_i=O(1/a)$
and the prefactors cost $O(\log a)$.

There is an integer $c$ depending only on $r$ such that
$m_{hc,a}((ca)^h)>0$ for $1\le h\le r$, $a\ge2$.
For quadratic forms take the determinant to power $c$. For cubic
forms take a power of the discriminant, choosing $c$ divisible by
all the degrees of these discriminants. Indeed singular cubics form
an irreducible hypersurface for $h\ge2$: singularity at a specified
projective point gives $h$ independent linear conditions, and a sum
of cubes omitting one variable has just one singular point.
The defining polynomial is a relative invariant and the scalar
weight fixes the character. Height one is immediate. Realize both
vectors on $hc$ symmetric slots of degrees two and three respectively,
and multiply in corresponding slots using $a=2u+3v$.
Consequently adding a rectangle of width $ca$ in the target preserves
a lower bound on multiplicity by highest-vector multiplication.

By Theorem~\ref{gain} it remains to take $b/a\to\infty$.
The square bound and Lemma~\ref{normal} allow $b\le a^2$ and
$\lambda_3\gtrsim b$. If $\lambda_2=O(a^2)$, reduce the first row
to total size $Ca^2$ for a sufficiently large fixed integer $C\ge2$.
This preserves $W'$ and gives a lower bound on $Q$ by monotonicity,
so the two estimates suffice.

Otherwise pass to $\lambda_2/a^2\to\infty$. Reduce the gaps
$g_i=\lambda_i-\lambda_{i+1}$ by multiples of $ca$, retaining a
partition $\eta$ of size $an$. If $\lambda_3=O(a^2)$, keep the gaps
from the third onwards and reduce $g_1,g_2$ into $[0,ca)$ and
$[3a^2,3a^2+ca)$ respectively. Then $6a\le n=O(a)$ and
\[
 W''\asymp\prod_{i\ge3}(1+\lambda_i/a)\to\infty,\qquad
 W'\lesssim(b/a)W''\lesssim(W'')^2 .
\]
If $\lambda_3/a^2\to\infty$, fix $h\ge3$ with $g_h/a^2\to\infty$
along a subsequence. Reduce this gap into $[2ra^2,2ra^2+ca)$ and
all others into $[0,ca)$. Now $n=2rha+O_r(1)$,
$W''\asymp a^{h-2}$ and $W'=O_r(a^{2r-3})$ since $\lambda_i\le a^3$.
In both cases the lower estimate exceeds the upper one.
\end{proof}

%% file: parts.tex
\section{Vector partitions with a prescribed number of parts}\label{parts}
We next give the coefficient estimates needed when $m=o(a^2)$.
Use a partition $\eta$ of bounded length with largest part between
two fixed positive powers of $a$. Define $R,A$ as in \eqref{scales}
using all parts of $\eta$ in the product, $A=\eta_1/R$.
Assume $A\log a=o(a)$. Both $R,A$ are between fixed positive powers
of $a$ since $\sqrt{\eta_1}\le R\le A^{\ell(\eta)}$. Put
\[
 G(z,X)=\prod_{d\le|\beta|\le D}(1-zX^\beta)^{-1},\qquad
 d\in\{1,2\},\quad a\le D\le\infty,\qquad z=e^{-\xi},\quad0\le\xi\le C .
\]
Use either one alphabet or the first letter separately. In the latter
case $[s_\eta]$ means ordinary coefficient extraction in that letter
and Schur extraction in the others. Let $W$ be one or $\prod(1-x_i)$.
Use the growing coordinates only in $\bar G$, with remaining partition
$\tau$ fixed on a subsequence. Add the half-sum shifts $(p+1)/2-j$
within each growing alphabet of size $p$ to get $\Lambda$.
At a positive real point associate to each part an independent
geometric variable on $\N$ of ratio $zX^\beta$. Write $S$ for the
vector sum and $N_0$ for the number of parts in $\bar G$.

\begin{lemma}\label{vec}
At the unique saddle $\E S=\Lambda$ for large $a$, set bounded-row
variables to $1/R$ and write $\alpha_i=-\log x_i$. Then
\[
 \alpha_i\asymp R/\eta_i\quad(\eta_i/R\to\infty),\qquad
 \alpha_i\asymp1\quad(\eta_i\asymp R),\qquad
 x_i\asymp(1+\eta_i)/R\quad(\eta_i=o(R)).
\]
For comparable long rows with ratio tending to one the corresponding
$\alpha_i$ have ratio tending to one. At this point
\begin{align}
 [s_\eta]W G(z,X)&\ge a^{-O(1)}G(z,X)X^{-\eta},\label{point}\\
 [z^j s_\eta]W G(z,X)&\ge a^{-O(1)}G(z,X)X^{-\eta}z^{-j}
                 \label{joint}
\end{align}
where \eqref{joint} requires $A\xi\to\infty$ and
$j-\E N_0=o(\sqrt{\Var N_0})$. All assertions may be taken on a
subsequence with limiting scale ratios.
\end{lemma}

\subsection{Pressure and moments}
Call growing rows long, medium or short according as $\eta_i/R$
tends to infinity, a positive finite limit or zero.
Group comparable rows within each alphabet. With a common representative
$j$ in each group use
\[
\begin{array}{c|ccc}
 &\text{long}&\text{medium}&\text{short}\\ \hline
 M_i&\eta_j/R&1&1\\
 e_i&1&1&\eta_j/R
\end{array}
\qquad x_i=e_i e^{w_i/M_i},\qquad p_i=\Lambda_i/(RM_i e_i).
\]
We have $\prod M_i\asymp R$. Pass to limits $z\to z_0>0$,
$\prod M_i/R\to c>0$. If there are $q$ long coordinates, then
\begin{equation}\label{press}
 R^{-1}\log\bar G\longrightarrow
 \mathcal F(z_0,w)=\frac{c}{\prod_{\rm long}(-w_i)}
 \sum_{h\ge1}\frac{z_0^h}{h^{q+1}}\prod_{\rm medium}(1-e^{h w_i})^{-1}.
\end{equation}
With short letters treated as independent small variables include
also $\prod_{\rm short}(1-x_i^h)^{-1}$ inside the sum.
The convergence holds with all fixed spatial derivatives on compact
subsets with negative long and medium parameters. Indeed each fixed
$h$ in the logarithmic expansion gives a Riemann sum, as $D/A\to\infty$.
For nonempty subsets $I$ of long coordinates put $M_I=\prod_{i\in I}M_i$.
Geometric summation gives
\begin{equation}\label{geombound}
      \sum_{d\le|\beta|\le D}|X^{h\beta}|
         \lesssim e^{-c' h/A}\sum_{I\ne\varnothing} M_I h^{-|I|}.
\end{equation}
Terms with no long coordinate decay exponentially in $h$.
Fixed spatial derivatives cost at most half the exponential decay
in each summand. This proves normal convergence on small complex
neighborhoods as well.

On the long and medium coordinates $\mathcal F-w\cdot p$ has compact
sublevel sets and positive definite Hessian. Indeed its positive
exponential measure spans all directions, the linear terms exclude
infinity and the integral or geometric factors diverge at zero.
Solve there with short letters set to zero, then use
$e^{w_i}\partial_{x_i}\mathcal F|_{x_{\rm short}=0}=p_i$ for short
coordinates. The same invertible triangular system as in
Section~\ref{saddle} gives the asserted real point and smooth
dependence on $p$. The products $-p_i w_i$ have a common limit on
long coordinates by \eqref{press}. In particular for these coordinates
$\eta_i\alpha_i/R$ has a common positive limit.

Writing $j_0=\E N_0$, we have
\begin{equation}\label{mean}
 c' R\le j_0\lesssim R+A\log(2+A).
\end{equation}
For the lower bound use a box of side lengths comparable with the
long scales. For the upper bound sum \eqref{geombound}.
At fixed $\xi>0$ the limit of $j_0/R$ is $z\partial_z\mathcal F$
at the limiting saddle. This tends to zero as $z\downarrow0$.
Indeed testing $w_i=-z^{1/(2t)}$ in the nonsparse minimization
($t$ the alphabet size) gives a minimum tending to zero, and
$z\partial_z\mathcal F=O(\mathcal F)$ there for small $z$ by the series.

Set $D_i=M_i\sqrt{Re_i}$, and in \eqref{joint} set
\[
 D_0^2=R+\sum_{|I|=2} M_I\log(2+1/\xi)+A/\xi .
\]
In these units the covariance matrix is bounded and uniformly positive
definite. To verify the upper bound, multiply \eqref{geombound} by
$h^{j-1}z^h$ and sum for $j=0,1,2,3$. The bounds are respectively
\[
 O(R),\quad O(R+A\log(2+1/\xi)),\quad O(D_0^2),\quad
 O(D_0^2(1+1/\xi)).
\]
They persist under fixed spatial parameter derivatives. A derivative
in short coordinates gives instead $O(R\prod e_i)$ with one factor
per distinct short index, by exponential decay in $h$.
After scaling, third cumulants are $o(1)$, since $Re_i\to\infty$,
$D_0\xi\to\infty$ and
$A\log(2+1/\xi)/(D_0\sqrt R)\le\sqrt{A\xi/R}\log(2+1/\xi)$.
For \eqref{point} only the spatial bounds are needed.
All bounds hold also for absolute sums after imaginary displacement
and for fixed $p$ derivatives.

A box of long coordinates in $[M_i,2M_i]$ and other coordinates in
$\{0,1\}$ dominates mass of order $R$ with product laws as in
\eqref{box}. This gives the covariance lower bound for the spatial
variables jointly with the count divided by $\sqrt R$.
If $D_0/\sqrt R\to\infty$, normalized mixed covariances with the count
tend to zero by the preceding estimates. For the count variance use
the largest axis at distances of order $A\xi$, giving order $A/\xi$.
On the two largest long axes $M_i\ge M_j$ use dyadic boxes with sides
$[M_i h,2M_i h]$, $[M_j h,2M_j h]$ from $h=\max(\xi,1/M_j)$ to a
constant. Each gives order $M_iM_j$ and
$M_iM_j\log_+(1/(\xi M_j))\lesssim A/\xi$. Omit this step if $q=1$.
Thus $\Var N_0\asymp D_0^2$ and at fixed spatial mean
$-\dd j_0/\dd\xi\asymp D_0^2$ by the Schur complement.

\subsection{Inversion}
The centered characteristic function $\Phi$ at spatial phases $\phi$
and count phase $\psi$ satisfies
\[
 |\Phi|\le\exp\{-cR\sum_i e_i\min(1,M_i^2\phi_i^2)\}
\]
by the product box. For \eqref{joint} pair each variance-contributing
part $\beta$ on the above axes and boxes with $2\beta$, using only
zero short and medium coordinates for the count. Overlap is bounded,
both parts are admitted, and their variances are comparable.
At least one of $\psi+\beta\cdot\phi,\psi+2\beta\cdot\phi$ has
circular distance at least $|\psi|/3$ from zero. A geometric variable
of variance $v$ has modulus $(1+2v(1-\cos\theta))^{-1/2}$.
Since $v\lesssim\xi^{-2}$, concavity of the logarithm yields
\[
             |\Phi|\le(1+c\psi^2/\xi^2)^{-c D_0^2\xi^2}.
\]
The two bounds together give uniform integrability with every fixed
polynomial weight in $y_i=D_i\phi_i$, $y_0=D_0\psi$.
Indeed the long-coordinate tails beyond the quadratic region cost
$e^{-cR}$, and $D_0\xi\to\infty$. The centered logarithmic series
has factors $e^{\ii v}-1-\ii v$, $v=h(\psi+\beta\cdot\phi)$.
The moment estimates give $O_J(|y|^2)$ for its fixed parameter
derivatives and a Gaussian approximation with $o_{C^J}(1)$ error
on bounded sets. In varying $p$ hold the count displacement $j-j_0$
fixed, so its additional phase tends to one.

Apply Section~\ref{alternation} in each alphabet, dividing the
hyperbolic sines by $\sqrt{e_i/e_j}/M_j$. Cross-group limits are
positive by \eqref{press} and the ordering of scales. Within groups
use the same Hessian argument. Each factor of $W$ if present is
multiplied by $M_i$ and has positive real limit. The normalized factors
are polynomially bounded in the scaled phases with fixed derivatives.
Substituting $y/R$ in the bounded tail gives a linear exponential as
before, now with coefficient
$zR^{-1}\sum_{d-1\le|\beta|\le D-1}X^\beta$ at the real point.
It has positive limit and the remaining terms of the logarithm are
$O(1/R)$ by \eqref{geombound}. The cross factors converge to one.
The alternating division argument gives a positive leading constant
after the within-group differences are extracted. All lattice gaps,
Jacobians, shifts and other extracted powers cost only polynomial
factors, and $G/\bar G=O(1)$ at the chosen point. This proves
Lemma~\ref{vec}.

%% file: shift.tex
\section{Absorbing a horizontal strip}\label{strips}
\begin{proposition}\label{shift}
For fixed $r$, if $m=o(a^2)$, $R=O(a)$ and $H/\log a\to\infty$
in \eqref{scales}, then eventually $Q\ge F$ for all $b\ge a$.
\end{proposition}
\begin{proof}
By Section~\ref{exact} take $m\ge a+1$, $k\ge2$, $a<b\le a+t k$
where $t=r-1$. Use $E$ of \eqref{upper1} and $G$ of Section~\ref{parts}
with $d=2,D=a$. For a proposed $\rho$ in Lemma~\ref{layers}
write $R',A'$ for its scales. In the applications $\rho_1\gtrsim a$,
$R'=O(a)$ and $A'\log a=o(a)$. At the spatial saddle take
$\xi_0=(\log a)^{1/4}/A'$. For $j$ within $o(D_0)$ of the count mean,
\begin{equation}\label{entropy}
 \log B_j(\rho)\ge\log E(X)+\alpha\cdot\rho
 -O(\log a+A'\xi_0+R'\xi_0^2\log a).
\end{equation}
Indeed parts larger than $a$ contribute $o(1)$ to the logarithm
since $\min\alpha_i\gtrsim1/A'$. At fixed $X$ put
$L(v)=\log G(e^{-v},X)$. By \eqref{geombound},
$L''(v)\lesssim R'\log a+A'/(v+1/A')$. The cost of the tilt is
$\int_0^{\xi_0}vL''(v)\dd v$, and
$(\xi_0D_0)^2\lesssim A'\xi_0+R'\xi_0^2\log a$.
Now apply \eqref{joint}. Bounded letters change the mean by $O(1)$.

We shall vary $\rho(j)$ continuously in one growing coordinate with
slope one, solving for a count mean $g(j)=j$. One may use the
spatial equations on all positive growing letters, holding bounded
letters aside. On the intervals below the varying coordinate is
uniformly unbounded. The other letters are fixed and can be classified
along a subsequence. The mean is continuous and
\[
           cR'\le g(j)\le C(R'+A'\log a)
\]
by \eqref{mean}, uniformly by selection of subsequences. Round a
solution to a neighboring legal integer, retaining its tilt and
resolving the spatial equations. The derivative of the mean with
respect to the spatial means is $\Cov(N_0,S)\Var(S)^{-1}$, of size
$O(D_0/D_i)$ in direction $i$ by the normalized covariance bounds.
Since the varying $D_i\to\infty$, the mean error is $o(D_0)$ and
\eqref{entropy} still holds.

\subsection*{When $R\asymp a$}
We use $K_n$ at $n=a+1$ to cover all $T_j$, $n\le j\le m$.
Take the last $i$ with $\mu_i/m\to1$. Since $A\ge R^{1/t}$,
$\mu_i-\mu_{i+1}$ exceeds every fixed multiple of $a$.
Let $\rho(v)=\mu-(n-v)\eps_i$, $c_0a\le v\le n$.
Here $R'\sim R,A'\sim A$. If $g(n)\le n$, choose $c_0$ small and
solve $g(v)=v$. Lemma~\ref{layers} gives $K_n\ge B_v(\rho)$ after
rounding, since $|\mu|+m=o(a^2)$. For any $\sigma$ in \eqref{upper1}
at step $j$ we have
\[
 \alpha\cdot(\rho-\sigma)\ge j\min_l\alpha_l-(n-v)\alpha_i
                                      \gtrsim a/A ,
\]
since $\alpha_i\sim\min_l\alpha_l$. The error in \eqref{entropy}
is $o(H)$, using the power lower bound on $A$. Bounding each
$[s_\sigma]E\le E(X)X^{-\sigma}$ at the same point pays for
polynomially many terms and steps.

If $g(n)>n$, keep $\rho=\mu$ and increase $\xi$ from $\xi_0$
until the mean equals $n$. Existence with $\xi=O(1)$ follows from
strict decrease and the small-$z$ limit after \eqref{mean}.
Then $K_n\ge a^{-O(1)} G(z,X)z^{-n}X^{-\mu}$.
Use the alternative upper bound following \eqref{upper2} at the same
point. Including empty and singleton parts costs a polynomial factor
and removing the size cap costs $1+o(1)$. Hence
$T_j/K_n\le a^{O(1)}z^{n-a+1}x_1^j\le a^{O(1)}e^{-cH}$ as desired.

\subsection*{When $R=o(a)$}
Compare each step $a<n\le\min(b,m)$ and let $d=m-n$.
We give an exact identity for small $d+|\nu|$ first.
Put $X=(x,Y)$, $J(Y)=\sum_{j\ge2}h_j(Y)$ and
$B(z)=\prod_{2\le|\gamma|\le a}(1-zx^{-1}X^\gamma)^{-1}$.
Removing empty parts in \eqref{row} and replacing $z$ by $z/x$
gives
\begin{equation}\label{single}
 K_n=[x^d s_\nu(Y)]W[z^n]\frac{B(z)}{1-z}
                 \prod_{y\in Y}\frac{1-y/x}{1-zy/x}.
\end{equation}
Dropping the count and size caps means removing $(1-z)^{-1}$,
setting $z=1$ and extending to all sizes. The result is
\begin{equation}\label{uncapped}
           [x^d s_\nu(Y)]E(X)\mathcal H[x^{-1}J(Y)] .
\end{equation}
Indeed split the parts according as they contain $x$ or not.
For $d+|\nu|<a/3$ this is exact, since shifted parts have positive
total degree and every degree-zero factor $zy/x$ consumes a tail
letter. The constant summand in the last plethysm covers
\eqref{upper2}.

Now let $d=O(k)$ and $d+|\nu|\ge a/3$. Then $k\gtrsim a$,
$m=O(k)$ and $k\le R^{3/2}=o(a^{3/2})$ by \eqref{scales}.
Choose a maximizing summand $\sigma$ of \eqref{upper1}, so
$\sigma_1\ge k$. Put $R_*=R(\sigma)$, $A_*=\sigma_1/R_*$.
If $R_*/(A_*\log a)\to\infty$, take a coordinate $i$ with
$\mu_i-\sigma_i\ge n/t$. Otherwise pass to $R_*/A_*=O(\log a)$
and take $i=2$. Indeed $\sigma_2/R_*\le R_*/A_*$ and
$A_*\ge R_*^{1/t}$, so $\sigma_2=o(k)$.

Use $\rho(v)=\sigma+v\eps_i$, $c_0R_*\le v\le c_1a$, with small
$c_1$ and smaller $c_0$. The remaining strip is horizontal.
Since $R_*\le R'\le R$ and $A'\le\sqrt m=O(a^{3/4})$, the mean
crosses $v$ on this interval. The rounded solution satisfies
$v\gtrsim R'\ge\sqrt k$, $v\lesssim R'+A'\log a$.
Thus $va/(|\mu|+m)\to\infty$, and $K_n\ge B_v(\rho)$.
The gain over the upper bound at the same point is $v\alpha_i$
in the logarithm. In the first case $A'\lesssim A_*$ and the gain
is $\gtrsim R'/A'\gg\log a$ with diverging ratio. In the second,
$\rho_i/R'=O(\log a)$ so the gain is $\gtrsim R'/\log a$.
Both dominate the error $O(\log a)+o(R'/A')$ in \eqref{entropy}
and the logarithm of the number of summands.

Finally take $k=o(d)$ and $d+|\nu|\ge a/3$, so $d\gtrsim a$ and
$d\asymp m$. Remove two boxes in distinct columns of $\nu$ leaving
a partition $\eta$, possible since $k\ge2$. By Pieri,
\eqref{uncapped} includes in addition to \eqref{upper2} at least
$[x^{d+1}s_\eta(Y)]E$. At its saddle from \eqref{point} this is
at least $a^{-O(1)}E(X)x^{-d}Y^{-\nu}$. Here $R'\asymp R$,
$A'\asymp A$ and each negative log tail coordinate exceeds
$1/A'$ by a factor tending to infinity.

To bound the error of uncapping, take absolute values at that
point. The extra factor $\mathcal H[x^{-1}J(Y)]$ costs
$\exp(O(R'/A'))$ by summing the geometric series on the tail
coordinates as in \eqref{geombound}, absorbing $x^{-1}$ in half
their decay. The factors $1/(1-y/x)$, Weyl factors and $W^{\pm1}$
cost at most polynomial factors. Oversized parts gain
$\exp(-ca/A')$ by retaining half their exponential decay.
For excess count raise $z$ in $B$ and the singleton denominators
to $\exp(c/A')$ with small fixed $c>0$. The mean along this change
is $O(R'+A'\log a)$ by the same geometric sums as \eqref{mean}
(the pure $x$ parts start at degree two before shifting).
Thus the absolute error is at most
\[
 a^{O(1)}E(X)x^{-d}Y^{-\nu}\exp\{-c'a/A'+O(R'/A')\}.
\]
It is absorbed by the extra term since $R'=o(a)$ and
$a/A'\gg\log a$ with diverging ratio. This proves $K_n\ge T_n$
in all remaining cases and completes the proof.
\end{proof}

%% file: transition.tex
\section{The transition in the number of parts}\label{transition}
\begin{proposition}\label{mixed}
Suppose $m=o(a^2)$, $k\gtrsim R$, $R=O(a)$ and $H=O(\log a)$,
with the notation of \eqref{scales}. Then eventually $Q\ge F$
for every $b>a$.
\end{proposition}

By Lemma~\ref{normal} it suffices to prove strict comparison for
$a<b\le a+|\nu|$. Put $B=R/A$. Then
\[
 H\to\infty,\quad 1\le B=O(H),\quad A,R=a^{1+o(1)},\qquad
 k\lesssim RB,\qquad b/A=O(H^2).
\]
Indeed $A\le R$, and the factors after $m/R$ in \eqref{scales}
multiply to $B$. Pass to limits $R/a\to\rho$ and of all row ratios
and $\log(1+\lambda_i)/\log a$.

\subsection{Positive colors}
Set $x_1=1$, $x=x_2$, $q=(x_3,\ldots,x_l)$, leaving a tail
$\chi$ after the first $l$ coordinates. We shall specify the cut
in each application. For now assume $|\chi|=a^{o(1)}$ and all retained
rows grow. Use the scales of Section~\ref{parts} on rows $2,\ldots,l$,
grouping rows with ratio tending to one. In particular
$M_2=A$, $w_2=-u$, $x=e^{-u/A}$, and $M_i=O(H)$ for $i\ge3$.
Include the first letter in the half-sum shift, so
$\Lambda_i=\lambda_i+(l+1)/2-i$, $p_i=\Lambda_i/(RM_i e_i)$
for $2\le i\le l$. Put $E_0=\operatorname{diag}(e_i)_{2\le i\le l}$.
For $\xi=\log z\le0$ and $a\le d\le b$ define
\[
 G_d(z)=\prod_{i+|\alpha|\le d}(1-zx^i q^\alpha)^{-1},\qquad
 P_d(z)=\prod_{\substack{i+|\alpha|\le d\\\alpha\ne0}}
                   (1-zx^i q^\alpha)^{-1}.
\]
The vector $\alpha$ is called the color of the part. Zero color includes
the empty part. The products with additional tail letters will be
indicated explicitly.

For $z$ bounded away from zero, the limits of $R^{-1}\log((1-z)G_d)$
and $R^{-1}\log P_d$ are respectively $\mathcal F$ of \eqref{press}
and
\[
 \mathcal F_+=\mathcal F-
 \one_{\{\text{one long coordinate}\}}\frac c u\sum_{h\ge1}z^h/h^2,
 \qquad c=\lim\prod M_i/R .
\]
At $z=1$ remove the empty part first. The derivation of \eqref{press}
only uses $d/A\to\infty$ for this limit. Moreover
$R^{-1}\partial_\xi\log P_d\to\partial_\xi\mathcal F_+$ even at $z=1$.
Indeed the $h$th term is bounded by
\[
           C e^{-c' h/B}\left(\frac1{Ah}+\frac1{h^2}\right).
\]
Sum the second-coordinate progression using $1+O(A/h)$, and the
nonzero colors using $\prod_{i\ge3}(1+C M_i/h)-1=O(B/h)$,
reserving part of their exponential decay. The first term sums to
$o(1)$. These estimates persist with fixed spatial derivatives,
including an $e_i$ for each distinct short index differentiated in
$w_i$. Extra count derivatives cost at most powers of $H$ for $P_d$
and additional powers of $(1-z)^{-1}$ for $G_d$.

Let $w(z)$ solve the limiting spatial equations of Section~\ref{parts}
at fixed $z$. Define
\[
             v_+=\partial_\xi\mathcal F_+(1,w(1))>0
\]
with short letters set to zero. Positivity follows from $k\gtrsim R$.
The limiting total count per $R$ increases strictly for $z<1$ by
the Schur complement, and tends to zero at zero. The spatial pressure
and its fixed derivatives converge also for varying $z\to1$.

For later use set $e_1=1$ and write the growing Weyl product after
the half-sum shift as $U W_0$, with
\[
 U=\prod_{1\le i<j\le l}\sqrt{e_i/e_j}/M_j,\qquad
 W_0=\prod_{1\le i<j\le l}
   \frac{2\sinh((\log x_i-\log x_j)/2)}{\sqrt{e_i/e_j}/M_j}.
\]
As in Section~\ref{alternation}, $W_0/\Delta_{\mathcal G}(p)\asymp1$
at the real saddles below. For distinct long scales use the common
limit of $\lambda_i(-\log x_i)/R$. For either product the modulus
on phases $\psi,\phi_i$ divided by the real value is bounded by
\begin{equation}\label{colorbox}
 \exp\{-c'R(\psi^2+\sum_{i=2}^l e_i\min(1,M_i^2\phi_i^2))\}.
\end{equation}
Use the box proof of \eqref{box}, taking the third coordinate in
$[M_3,2M_3]$ if long and in $\{1,2\}$ otherwise, so every chosen
part has positive color.

\subsection{A saddle including the count}
First assume $H=o(\log a)$ or $\rho v_+\ge1$. Put in $\chi$ all
rows whose logarithmic exponent tends to zero. Then $Re_i\ge a^\delta$
for retained letters and some $\delta>0$. With
$T=\operatorname{diag}(1,E_0)$ define
\[
 S_{n,d}=\min_{\xi<0,w}\left(\log G_d-n\xi-
           \sum_{i=2}^l\Lambda_i\log x_i\right),\qquad
 J_d=R^{-1}T^{-1/2}\nabla^2_{\xi,w}\log G_d\,T^{-1/2}.
\]
Restrict $a\le n,d\le\min(b,a+\eta R)$. For bounded $B$ take $\eta$
a large constant covering the whole interval. For $B\to\infty$
take $\eta>0$ sufficiently small, except that at $\rho v_+=1$,
$H\asymp\log a$ take $\eta=1/\log a$.

At the unique minimum, $w$ stays in an interior compact set,
$z\gtrsim1$ and
\begin{equation}\label{countgap}
                          1-z\ge a^{-o(1)} .
\end{equation}
Indeed solve the spatial equations first at fixed $z$. They converge
to those for $w(z)$ by the pressure estimates. The count increases
strictly along this solution from below $a$ at small fixed $z$ to
infinity by the empty part. If $\rho v_+>1$ the solution stays away
from one by choosing $\eta$ small. Otherwise $z\to1$, since either
$R=o(a)$ or there are at least two long letters and the limiting
count at fixed $z<1$ is strictly less than $v_+$. Write
$s_+=\partial_\xi\log P_d$, so $s_+/R\to v_+$ in the latter regimes.
Integration of the zero-color progression gives
\begin{equation}\label{axis}
 n-s_+=\sum_{i=0}^d\frac{zx^i}{1-zx^i}
       \ge\frac A u\log\frac{1-zx^d}{1-z}.
\end{equation}
This gives \eqref{countgap} if $H=o(\log a)$, or if $n-s_+=o(a)$
at the critical equality. The argument holds also for convex
combinations of two objectives before minimization, using $a$ as
the upper limit in the lower bound.

We need the following precision, with $C_d=z h_{d-1}(1,x,q)$ at
the minimum:
\begin{equation}\label{countasym}
 M_{n,d}(\mu)=
 \frac{e^{S_{n,d}}U}{(2\pi R)^{l/2}\prod_{i=2}^l M_i\sqrt{e_i}}
 \frac{C_d^{|\chi|}f^\chi}{|\chi|!}
 \frac{W_0}{\sqrt{\det J_d}}(1+O(a^{-c_1}))
\end{equation}
for some $c_1>0$. Moreover, for two pairs at distance
$g=|n'-n|+|d'-d|$, the log ratio after removing the exponentials is
\begin{equation}\label{change}
                 O(g a^{-1+o(1)}+a^{-c_1}).
\end{equation}

Here are details controlling the errors. The box in \eqref{colorbox}
gives $J_d\ge c'I$. Fixed normalized derivatives cost $a^{o(1)}$
by \eqref{countgap} and the short-coordinate factors. The Jacobian
$T^{-1}\nabla^2\log G_d/R$ has entries $a^{o(1)}$ and determinant
$\det J_d\gtrsim1$. Thus fixed derivatives of the saddle in $p$ cost
$a^{o(1)}$. Along a convex combination of objectives the normalized
equations change by $g a^{-1+o(1)}$ including those derivatives.
Indeed each additional shell of degree $h$ contributes terms with
$x^h(q/x)^\alpha$, whose geometric sums cost powers of $H$, even
after differentiation since $h/A=O(H^2)$. This proves the same
variation bound for the saddle, $J_d$ and $\log C_d$ since $C_d\asymp R$.
It applies to $\log W_0$ after dividing differences by $p_i-p_j$
using one extra derivative. At the critical equality, for the
difference quotients one may take parameter boxes of radius
$o(1)$ containing the segments from a point to its within-group
permutations, since these groups have limiting ratio one.
Then \eqref{countgap} holds throughout. These arguments prove
\eqref{change} given \eqref{countasym}.

For tail variables $Y$ extract $s_\chi(Y)$ from the cross product
$\prod_{i\le l,y\in Y}(1-y/x_i)$ times the enlarged product divided
by $G_d$. The logarithm of the ratio is
\[
 \sum_{h\ge1,\ 1\le j\le d}\frac{z^h}{h}
                  h_{d-j}(1,x^h,q^h)h_j(Y^h).
\]
Its linear term is $C_d h_1(Y)$. The degree-$t$ terms for $t\ge2$
have absolute coefficient sum at most $C^t R$ by geometric summation.
Exponentiating after removing the linear term gives $(C')^tR^{t/2}$.
The cross product costs $O(Ra^{-\delta})$ per degree. Conversion to
Schur coefficients uses only a bounded Weyl denominator and polynomially
many partitions. Thus the residual degree-$t$ Schur norm is at most
$(C''R a^{-c_2})^t$ for some $c_2>0$, also at complex phases.
By Pieri the coefficient from $s_\zeta h_1^{|\chi|-t}$ is
$f^{\chi/\zeta}\le f^\chi$. Since $|\chi|=a^{o(1)}$, the extracted
factor divided by $C_d^{|\chi|}f^\chi/|\chi|!$ at the real point is
bounded on all phases. On
$|h|\le\log^2 a$, $h=\sqrt R\,T^{1/2}(\psi,(M_i\phi_i)_{i\ge2})$,
it equals $1+O(a^{-c_3})$, since the linear coefficient changes
relatively by $O(a^{-\delta/2+o(1)})$. Fixed $p$ derivatives obey
the same estimate with reduced $c_3$: they contribute polynomials
in $t,|\chi|$ and $a^{o(1)}$, and the linear coefficient difference
keeps a phase factor.

Outside this ball \eqref{colorbox} costs more than any power of $a$.
Inside, the centered exponent is $-h^tJ_d h/2+O(a^{-\delta/2+o(1)})$
with fixed derivatives, since each distinct short index gives an $e_i$
in the numerator of the third moment. The normalized Weyl product
changes by the same order. Gaussian integration gives an absolute
power saving in $W_0/\sqrt{\det J_d}$ with its fixed derivatives.
Divide the alternating error by the within-group gaps as in
Section~\ref{alternation}. Since $\det J_d\le a^{o(1)}$, this proves
\eqref{countasym}.

\subsection{Comparing the two changes of degree}
Suppose first $B\to\infty$ and $b\le a+\eta R$. At the target saddle
\[
 S_{b,a}-S_{a,b}\ge(b-a)(-\log z)-(\log G_b-\log G_a).
\]
Each shell of size $h>a$ contributes $O(Bx^h)$ to the logarithm,
since $\prod_{i\ge3}(1-x_i/x)^{-1}=O(B)$.
Here $s_+\gtrsim R$, so choose $\eta$ with $s_+-\eta R\gtrsim R$.
By \eqref{axis}, $x^a/(1-z)\lesssim e^{-cB}$.
The shell difference is $o((b-a)(1-z))$ and even the full tail
$\log G_\infty-\log G_a=O(Rx^a)=o(\eta R(1-z))$, since
$B\asymp\log a$ when $\eta=1/\log a$. Now use
\eqref{countgap} and \eqref{change}.
For $b>a+\eta R$ take $n'=a+\lfloor\eta R\rfloor$. Use
$M_{n',a}$ as a lower bound on the target by monotonicity.
At this saddle bound the source by its weight space, dropping the
width cap and setting tail letters to $1/R$. The log bound is
\[
 S_{n',a}-(n'-a)(-\log z)+\log G_\infty-\log G_a+a^{o(1)} .
\]
Indeed tail letters add $O(1)$ to the logarithm and cost
$|\chi|\log R$ in extraction. Shifts cost $O_r(\log a)$.
The saving $a^{1-o(1)}$ dominates the logarithms of all prefactors.

For bounded $B$ we have $\rho=0$, $H=o(\log a)$. Let $q_*$ be the
nonempty list of limiting medium letters at $w(1)$ and put
\[
 C_+=\prod_{\alpha\ne0}(1-q_*^\alpha)^{-1}>
 C_0=\prod_i(1-(q_*)_i)^{-1}.
\]
Here the left product includes all unit vectors and additional terms.
From the positive-color pressure, $s_+/A\to(\log C_+)/u_*$,
$u_*=-w_2(1)$. The integral error in \eqref{axis} is at most
$(1-z)^{-1}=a^{o(1)}=o(A)$. Thus
\[
                    -\log z=(C_++o(1))e^{-un/A}.
\]
The $u$ values at these saddles differ by $o(1/H)$. Indeed
$1-z=O(e^{-cH})$, and at fixed $w$ the spatial equations at $z$
and one differ by $O(H^{O(1)}e^{-cH})$. For positive colors use
geometric sums, for zero color integrate the count derivative bounded
by $O(1+\log(1/(1-z)))$. The missing shells obey the same bound,
and the spatial Jacobian is uniformly invertible.
For $a\le j<b$, bound $S_{j+1,a}-S_{j,a}$ below at its new minimum
by the last display with $n=j+1$. Bound $S_{a,j+1}-S_{a,j}$ above
at its old minimum by the new shell
$(C_0+o(1))e^{-u(j+1)/A}$, summing the first logarithmic term.
Since $(j+1)/A=O(H)$ here, the variation of $u$ costs relative $o(1)$.
The strict gap gives $S_{b,a}-S_{a,b}\ge(b-a)a^{-o(1)}$.
Equation~\eqref{change} completes this case.

\subsection{Interpolation when empty parts remain}
It remains to take $H\asymp\log a$, $\rho v_+<1$. Keep all growing
coordinates, so $\chi$ is fixed. The zero-color contribution for $j$
parts of width $d$ is the Gaussian binomial
\[
 G^0_{d,j}(x)=\prod_{i=1}^d\frac{1-x^{j+i}}{1-x^i}.
\]
Set $g=b-a$. For the positive-color count $j$ interpolate linearly
with parameter $\theta\in[0,1]$ between the logarithms
\[
 \begin{array}{ll}
 L_0(j)=\log G^0_{a,b-j},&K_0(z)=\log P_a(z),\\
 L_1(j)=\log G^0_{b,a-j},&K_1(z)=\log P_b(z).
 \end{array}
\]
We suppress $\theta$ in $L,K$. Extend $L$ to real $j$ by the product
formula, using logarithmic series on the phase interval. Choose
$\delta>0$ with $\rho v_+<1-3\delta$, $j_0=\lfloor(1-\delta)a\rfloor$,
and consider
\[
 Z_\theta=\sum_{j=0}^{j_0}e^{L(j)}[z^j]e^{K(z)},\qquad
 D(j,z)=L_0(j)-L_1(j)-(K_1(z)-K_0(z)).
\]
The endpoints completed by the omitted counts are the target and
source characters at first letter one. The negative derivative inserts
$D(j,z)$ inside each extraction.

With tail letters zero solve, using partial derivatives,
\begin{equation}\label{inter}
 s=\partial_\xi K,\qquad \xi=\partial_j L(s),\qquad
 E_0^{-1}\nabla_w(L(s)+K(z))/R=p .
\end{equation}
Put $\mathcal S=L(s)+K(z)-s\xi-\sum_{i=2}^l\Lambda_i\log x_i$ and
$V=R^{-1}E_0^{-1/2}\nabla_w^2(L(s)+K(z))E_0^{-1/2}$.
Uniformly in $\theta$,
\[
 s/R\to v_+,\quad s\le(1-2\delta)a,\quad
 \xi=O(a^{-c}),\qquad w\to w(1),\quad c'I\le V\le C'I .
\]
Indeed eliminate $\xi$ in terms of $s/R,w$ by
\[
 -\partial_j\log G^0_{d,n-j}
       =\frac uA\sum_{i=1}^d(e^{u(n-j+i)/A}-1)^{-1}.
\]
For $n-j\ge\delta a$ this is $O(a^{-c})$ with fixed derivatives
in the scaled variables, as $H\asymp\log a$. The numerator factors
of the Gaussian binomial disappear in the limiting spatial equations
and the denominator supplies the zero-color terms. Extra count
derivatives of $K/R$ cost only logarithmic powers. Thus the limiting
system is triangular with invertible spatial block and $s/R=v_+$.
This proves the assertions by the implicit function theorem, with
smooth dependence on $p,\theta$.

\paragraph{Sign at the saddle.}
Write $\omega=D(s,z)$ and $\Omega=A x^{a-s}(1-x^g)$. We claim
\begin{equation}\label{positive}
                   \omega\asymp\Omega\ge a^{-O(1)} .
\end{equation}
The identity
\[
 L_0(j)-L_1(j)=
   \sum_{h\ge1}\frac{x^h(x^{ha}-x^{hb})(x^{-hj}-1)}{h(1-x^h)}
\]
gives at $s$ a first term asymptotic to
$(A/u)x^a(1-x^g)(x^{-s}-1)$ and remainder $O(a^{-c}\Omega)$,
since $s/A\asymp B\gtrsim1$. The positive-color shells give
$K_1-K_0=O(AB x^a(1-x^g))$, which is $o(\Omega)$ for $B\to\infty$.
For bounded $B$ use the same constants $C_+,C_0$ as above:
$x^{-s}\to C_+$ by the count equation, and
$(K_1-K_0)/((A/u)x^a(1-x^g))\to C_0-1$ by the shell sums.
Their strict separation proves \eqref{positive}.

\paragraph{Inversion of the derivative.}
Write $\mathcal M$ for multiplication by the full Weyl denominator
followed by extraction of the specified powers in all letters except
the first. We show
\begin{equation}\label{derived}
 \mathcal M(-\partial_\theta Z_\theta)=
 (1+o(1))\frac{e^{\mathcal S}U R^{|\chi|}\omega}
 {(2\pi R)^{(l-1)/2}\prod_{i=2}^lM_i\sqrt{e_i}}
 \frac{W_0}{\sqrt{\det V}}\,\frac{\gamma^{|\chi|}f^\chi}{|\chi|!},
\end{equation}
where $\gamma=z((1-\theta)h_{a-1}(1,x,q)+
\theta h_{b-1}(1,x,q))/R\asymp1$.
At each endpoint the omitted counts contribute
$e^{\mathcal S}O_N(a^{-N})$ for every fixed $N$.

Use phases $\phi_i$, tail letters $Y/R$ on unit circles, and a tilde
for evaluation at these complex letters. Write
$h_i=\sqrt{Re_i}M_i\phi_i$ and $T_0=\exp(L(s)+K(z)-s\xi)$.
For integer $j$, positivity of the Gaussian binomials gives
$|e^{\widetilde L(j)}|\le e^{L(j)}$, also for the geometric
interpolation. Concavity gives $L(j)-j\xi\le L(s)-s\xi$.
The inserted factor is polynomially bounded on the contours
and the extra tail letters cost $O(1)$ in the logarithm.
By \eqref{colorbox} discard $|h|>\log^2 a$ at cost
$T_0 O_N(a^{-N})$ before the spatial extraction. Also retain only
\[
                      |j-s|\le\sqrt R\,\log^p a
\]
for a sufficiently large fixed $p$ (here an exponent).
Indeed $\partial_\xi^2 K\le R\log^{C_1}a$ within $R^{-1/2}\log^2a$
of the saddle, since every positive color uses a letter after the
second. Tilt by $\pm R^{-1/2}$ and use $\partial_\xi K=s$,
taking $p>C_1+3$. The same bound holds with a fixed polynomial
weight or with the absolute shell series inserted. This proves the
endpoint assertion as well.

On the retained phases we have
\begin{equation}\label{counttay}
 -\partial_\theta Z_\theta=
 e^{\widetilde L(s)+\widetilde K(z)-s\xi}\omega
       (1+O_{C^J}(a^{-c'}))+T_0 O_N(a^{-N}),
 \qquad J=\deg\Delta_{\mathcal G}.
\end{equation}
Here the smooth error denotes the retained Taylor terms, with
derivatives in the row parameters at fixed phases. We give details
because $\omega$ can be small. Put $t_j=(j-s)/\sqrt R$.
Expand $\widetilde L(j)-\widetilde L(s)-(j-s)\xi$ in $t_j$.
The linear coefficient is $O_{C^J}(a^{-c})$ by \eqref{inter} and
$|A\phi_2|\le R^{-1/2}\log^2 a$. For $v\ge2$ the geometric series gives
\[
 R^{v/2}\partial_j^v\widetilde L(j)
          =O_{C^J}(R^{1-v/2}B^{v-1}a^{-c})
\]
throughout the interval, decreasing $c$ to absorb powers of logs.
Thus the exponential can be replaced by a polynomial in $t_j$
with constant one, other coefficients $O_{C^J}(a^{-c'})$ and
absolute error $O_N(a^{-N})$. First expand the logarithm beyond
$2N+6$ and then the exponential beyond $(N+2)/c'$, increasing $N$
to absorb polynomial factors. The series for $L_0-L_1$ likewise
gives coefficients of order $v$ bounded after division by $\Omega$
by $R^{-v/2}\log^{O_v(1)}a$. Leave the count variable in $K_1-K_0$.
The shell bounds give
\[
 \partial_\xi^v(\widetilde K_1-\widetilde K_0)
       =O_{C^J}(\Omega\log^{O_v(1)}a),\qquad
 \widetilde D(s,z)/\omega=1+O_{C^J}(a^{-1/2+o(1)}).
\]
Indeed each spatial derivative costs powers of $H$, and a short
coordinate supplies $e_i$ with $e_i|M_i\phi_i|\le R^{-1/2}\log^2 a$.
Differentiating $s$ costs $O(R)$ but each $s$ derivative in the
series brings $1/A$. Logarithmic derivatives of $\omega,\Omega$
therefore cost only powers of logs.

Extend the Taylor sums to all $j\ge0$ by the same count tail bound.
Here $|e^{\widetilde L(s)}|\le C e^{L(s)}$ by comparison with the
nearest integer and the bounded derivative on that unit interval.
Summing a term $t_j^v$ amounts to applying
$R^{-v/2}(\partial_\xi-s)^v$ to $e^{\widetilde K}$ or
$e^{\widetilde K}\widetilde D(s,z)$ with $s$ fixed.
After division by $e^{\widetilde K}$ and, in the second case, by
$\omega$, all these moments and their fixed derivatives are bounded
by powers of logs. In fact
$(\partial_\xi\widetilde K-s)/\sqrt R$ has this bound by the real
identity and the phase estimate, as does
$R^{-v/2}\partial_\xi^v\widetilde K$ for $v\ge2$ by the positive-color
bounds. This proves \eqref{counttay}.

The bounded tail gives $\gamma h_1(Y)+o_{C^J}(1)$ in the logarithm,
as in Section~\ref{alternation}. The centered spatial exponent at
bounded $h$ is $-h^t Vh/2+o_{C^J}(1)$ by \eqref{inter}.
Normalized second derivatives are bounded along the phase segments,
since derivatives in $\xi$ from the implicit solution carry
$O(a^{-c})$ and absorb logarithmic powers. Third-order remainders
vanish since $Re_i\to\infty$. Equation~\eqref{colorbox} bounds the
integrand and its fixed derivatives by a polynomial times a Gaussian.
The retained Taylor terms are equivariant under group permutations,
so after multiplying by $W_0$ the integral is alternating on the
symmetric truncated domain. Division by the row differences proves
\eqref{derived}, since $N$ can be arbitrarily large.

Finally $\partial_\theta\mathcal S=-\omega$ by stationarity.
This is negative with polynomially bounded magnitude. The prefactor
in \eqref{derived} is bounded below by an inverse power by
\eqref{positive} and the lattice gaps. Integration even on a sufficiently
short inverse-polynomial interval at zero dominates both endpoint
errors. Thus $Q>F$, completing Proposition~\ref{mixed}. \hfill$\square$

%% file: binary.tex
\section{A neighborhood of two rows}\label{two}
\begin{proposition}\label{binary}
Fix $c>0$. If $m\ge ca^2/(\log a)^2$ and $|\nu|=o(\sqrt m)$,
then $Q\ge F$ eventually for $b\ge a$.
\end{proposition}
\begin{proof}
Write $K=|\nu|$, $M=\sqrt m$, $g=b-a$. By Lemma~\ref{normal}
take $\nu$ noncolumn and $1\le g\le K$. Then $K\ge2$,
$a\asymp b$ and $M\lesssim a\lesssim M\log a$ since $2m\le ab$.
We keep the two binary letters together. In this range the difference
of two characters, taken before inversion, has a useful first-order
factor even when their separate leading estimates coincide.

\subsection*{Hook products}
Use $e^{z/2},e^{-z/2}$ and $h=\ell(\nu)$ further letters $Y$.
Write
\[
 G_{d,n}(z)=\prod_{t=1}^n\frac{\sinh((d+t)z/2)}{\sinh(tz/2)},
 \qquad u_0=(ab-K-2m+1)/2 .
\]
Choose $0\le i,j\le h$, put $p=i+j$, and group inner factors by
positive $Y$-degree $v$, with counts $n_v$, $\sum v n_v=K-p$,
$l=\sum n_v$. Choose partitions $\rho_v\vdash n_v$. For a cell $s$
write $c_s$ for column minus row and $H_s$ for hook length. Put
\begin{align*}
 Q_{\boldsymbol\rho}(z)&=G_{a,b-l}(z)
   \prod_{v\ge1}\prod_{s\in\rho_v}
     \frac{\sinh((a-v+1+c_s)z/2)}{\sinh(H_s z/2)},\\
 c_{i,j,\boldsymbol\rho}&=[s_\nu(Y)]e_i(Y)e_j(Y)
                               \prod_{v\ge1}s_{\rho_v}[h_v(Y)] .
\end{align*}
Use $F_{\boldsymbol\rho}$ for the product with $a,b$ interchanged.
Here $e_i$ denotes the elementary symmetric function. By Cauchy
decomposition on each group and principal specialization of the
Schur determinant, the multiplicity difference equals
\begin{align}
 Q-F&=\sum_{i,j,\boldsymbol\rho}(-1)^p c_{i,j,\boldsymbol\rho}
             I_{\boldsymbol\rho}(u_0+(i-j)/2),\label{sumdiff}\\
 I_{\boldsymbol\rho}(u)&=\frac1{2\pi}\int_{-\pi}^\pi
       2\sinh(z/2)(Q_{\boldsymbol\rho}(z)-F_{\boldsymbol\rho}(z))
                         e^{-uz}\dd\theta,\qquad z=\beta+\ii\theta .
 \nonumber
\end{align}
Indeed the cross Weyl factors give $e_i e_j$ with the signs and
shifts shown, and the binary factor gives $2\sinh(z/2)$ after the
half-unit shift. Frequencies are integral, so $\beta$ can be chosen
separately in each estimate. All $c_{i,j,\boldsymbol\rho}$ are
nonnegative. Call terms with $l\ge9K/10$ long, and long terms with
$p=0$ principal. Only nonzero coefficients need be considered.

\subsection*{Uniform localization}
Take $0\le\beta\lesssim1/M$ if $a/M$ is bounded, and
$\beta\asymp1/M$ if $a/M\to\infty$. For either product $P$,
uniformly over the groups,
\begin{align}
 V_P=(\log P)''(\beta)&\asymp M^3,\qquad
 |(\log P)'''(\beta+\ii\theta)|\lesssim aM^3
 \quad (|\theta|\le M^{-3/2}\log^2 a),\label{binvar}\\
 |P(\beta+\ii\theta)|&\lesssim
 \sqrt M\,P(\beta)\exp\{-c'M\min(1,M^2\theta^2)\},
                      \qquad |\theta|\le\pi .\label{bintail}
\end{align}
For \eqref{binvar} the first factor gives the sum of
$J_\beta(t)-J_\beta(d+t)$, $1\le t\le n$, where
$J_z(t)=t^2/(4\sinh^2(tz/2))$ and $d,n\asymp a$.
At zero subtract $1/z^2$ before taking limits. For bounded $a/M$
use strict decrease in $t$ and continuous scaling. Otherwise restrict
to $M\le t\le2M$ for the lower bound and sum $J_\beta(t)$ for the
upper bound. Each further factor contributes $O(M^2)$ and the hook
products have nonnegative variance as characters. The third derivative
bound follows by scaling $\log(\sinh w/w)$ near a compact interval,
or by $\Re z\asymp1/M$ and exponential decay for large arguments.

For \eqref{bintail} use the subset formula for $G_{d,n}$, the centered
sum of $n$ distinct integers from $1,\ldots,d+n$. Take independent
Bernoulli variables of probabilities $(1+e^{\beta t-h_0})^{-1}$ with
$h_0$ chosen for mean count $n$. Conditioning on that count gives the
tilted subset distribution up to reflection. There is a consecutive
block of order $M$ probabilities bounded away from zero and one and
total variance of order $M$. This is immediate for bounded $\beta a$,
and otherwise integral comparison gives $h_0/\beta=n+O(M)$ and
geometric tails outside the transition. The probability of the mean
count is of order $M^{-1/2}$ by Fourier inversion: the centered log
has cubic error $O(M|t|^3)$ near zero and the modulus is bounded by
$e^{-cMt^2}$ on the circle. In the numerator introduce the count
phase $t$. The block gives the upper bound
$\exp(-c\sum_j(1-\cos(t+j\theta)))$, yielding \eqref{bintail}
by the interval estimate of Section~\ref{saddle}. All remaining
characters are bounded by their real values.

For each principal term take $\beta=0$ if $u_0\le M^{3/2}$ and
otherwise solve $(\log Q_{\boldsymbol\rho})'(\beta)=u_0$.
These choices are admissible. The highest exponent of the product is
$(ab-K)/2-\sum_v\sum_i(i-1)(\rho_v)_i$, so the required deficit
is $m-1/2-O(K^2)\sim m$. The first factor has deficit
\[
       \sum_{t=1}^n\left(\frac t{e^{\beta t}-1}
                        -\frac{d+t}{e^{\beta(d+t)}-1}\right)
             \lesssim\beta^{-2}.
\]
The remaining deficit is at most $K/\beta$. At a large constant
divided by $M$ the deficit is too small, and when $a/M\to\infty$
a small constant divided by $M$ gives too much from $t\le1/\beta$.
Strict convexity gives uniqueness, and \eqref{binvar} gives
$\beta\gtrsim M^{-3/2}$ in the positive case.

\subsection*{Taking the difference}
Define
\[
 D_z(t)=\log\frac{\sinh((b+t)z/2)}{\sinh((a+t)z/2)},\qquad
 \delta=-D_\beta'(0)=\int_a^b\frac{\beta^2\dd v}{4\sinh^2(\beta v/2)} .
\]
Use continuation at zero and differentiate in $t$. We have
$\delta\ge a^{-O(1)}$ since $a/M=O(\log a)$.
For $|t|=O(K)$ on the local arc of \eqref{binvar},
$-D_z'(t)=(1+o(1))\delta$: the relative change of the integrand
is $O(K/M+a|\theta|)=o(1)$. Put $b_s=v-1-c_s$ for $s\in\rho_v$.
Cancellation in the products gives
\[
 \log(Q_{\boldsymbol\rho}/F_{\boldsymbol\rho})
   =\sum_{t=0}^{l-1}D_z(-t)-\sum_{v,s}D_z(-b_s).
\]
For a long term match the cells with $0,\ldots,l-1$ so $b_s\le t_s$.
Number $\rho_1$ in row order starting at zero and place the other
cells afterwards. Indeed $n_1\ge2l-(K-p)\ge4K/5$ and for $v\ge2$,
$b_s\le v+n_v-2\le2(K-p-l)\le K/5$.
Let $J_{\boldsymbol\rho}=\sum(t_s-b_s)$. It is positive for a principal
term, since if there are no higher groups then $\rho_1=\nu$ is
noncolumn. Adding a box to $\rho_1$ increases $J$ by
$l+c_{\rm new}\ge l-n_1\ge0$. Integrating along the matched intervals
gives $(1+o(1))\delta J_{\boldsymbol\rho}$ for the log ratio, with
exact equality of products at $J=0$. For short terms the absolute
log ratio is $O(\delta K^2)$.

Put $\omega_{\boldsymbol\rho}=\min(1,\delta J_{\boldsymbol\rho})$
for long terms, $\min(1,\delta K^2)$ otherwise, and
\[
 U_0=M^{-3/2}e^{-u_0\beta}
 \begin{cases}u_0/M^3&u_0\le M^{3/2},\\ \beta&u_0>M^{3/2}.\end{cases}
\]
At the point for any principal term we have
\begin{align}
 |I_{\boldsymbol\rho}(u_0+(i-j)/2)|
 &\lesssim(1+p)U_0\omega_{\boldsymbol\rho}
                 \max(Q_{\boldsymbol\rho}(\beta),F_{\boldsymbol\rho}(\beta)),
 \label{binup}\\
 I_{\boldsymbol\sigma}(u_0)&\asymp
 U_0\omega_{\boldsymbol\sigma}Q_{\boldsymbol\sigma}(\beta)>0
 \quad\text{for the chosen principal term }\boldsymbol\sigma .
 \label{binlow}
\end{align}
Indeed \eqref{bintail} discards the outer arc with arbitrary power
savings. On the local arc \eqref{binvar} bounds the modulus relative
to the real point by $e^{-cM^3\theta^2}$. When $\delta J$ is small
the log ratio bound supplies the extra factor $\omega$. For the
principal term $1-F_{\boldsymbol\sigma}/Q_{\boldsymbol\sigma}$
equals its positive real value times $1+o(1)$, also if $\delta J$
diverges. At positive $\beta$ the linear phase cancels at the saddle,
$p\beta=o(1)$, and the odd part of $\beta+\ii\theta$ integrates to
zero against the leading Gaussian. Its errors are relative $o(1)$
since $\beta\gtrsim M^{-3/2}$. At zero use evenness to replace the
amplitude by $2\sin(\theta/2)\sin(u\theta)$, bounded by
$C(1+p)u_0\theta^2$ since $u_0\ge1/2$. The main integral is
\[
 \int_{\mathbb R}\theta\sin(u_0\theta)e^{-V_Q\theta^2/2}\dd\theta
 =\sqrt{2\pi}\,u_0V_Q^{-3/2} e^{-u_0^2/(2V_Q)} .
\]
The same quadratic bound controls all errors relatively, including
when the first two rows agree.

\subsection*{Summing the other terms}
For a long term with $p>0$, expand $s_{\rho_1}e_i e_j$ by two
vertical strips. Each path ending at $\sigma_1$ assigns the weight
$c_{0,0,\boldsymbol\sigma}$ of the corresponding principal term,
keeping all higher groups. At its chosen point, for either product,
\[
 \frac{P_{\boldsymbol\rho}}{P_{\boldsymbol\sigma}}
       \le(CK/M)^p f^{\rho_1}/f^{\sigma_1}.
\]
To check one box, write $[t]=\sinh(t\beta/2)/\sinh(\beta/2)$.
The new numerator times the change in the zero group is
$[a+c_{\rm new}][b-l]/[a+b-l]$ on the target side, at least a
constant times $M$ after cancellation of exponentials. Interchange
$a,b$ for the source. The reciprocal integer hook product changes by
$f^{\rho_1+\square}/((n_1+1)f^{\rho_1})$. Passing to quantum integers
costs $1+o(1)$ per box since at most $K$ hooks change and
$(\log([t]/t))'=O(K/M^2)$ up to $K$.
For fixed $i,j,\sigma_1$, summing $f^{\rho_1}$ over the paths gives
at most $f^{\sigma_1}$ by filling the two strips in a fixed legal
order and recovering them from the prefixes. Since $\omega$ cannot
decrease on adding boxes, \eqref{binup}--\eqref{binlow} bound the
relative cost by $O(\sum_{p\ge1}(1+p)^2(CK/M)^p)=o(1)$.

For short terms use the point of the principal configuration $(\nu)$
with only degree-one groups. The same hook comparison gives
\[
 \frac{P_{\boldsymbol\rho}}{P_{(\nu)}}\le
 C^K M^{l-K}\frac{K!}{\prod_v n_v!}\frac{\prod_v f^{\rho_v}}{f^\nu}.
\]
Indeed each numerator combines with a zero-group step as above,
and all quantum hook errors together are $\exp(O(K^3/M^2))\le C^K$.
By tensor-power decomposition,
\[
 \sum_{(\rho_v)}c_{i,j,\boldsymbol\rho}\prod_v f^{\rho_v}
       =[s_\nu]e_i e_j\prod_v h_v^{n_v}\le[s_\nu]h_1^K=f^\nu .
\]
The multinomial $l!/\prod n_v!$ is at most $2^K$ by counting
compositions. Summing the ratios costs at most
$(C')^K(K/M)^{K/10}$, still $o(1)$ after multiplication by
$(1+p)K^2$ to cover the ratio of the $\omega$ factors.
For bounded $K$ use $K-l\ge1$. Thus the principal contributions
dominate in \eqref{sumdiff}. This proves the proposition and finishes
the proof of Theorem~\ref{main}.
\end{proof}